\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=28mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\N}{\mathbb N}

\newcommand{\Sym}{\operatorname{Sym}}

\providecommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\title[Frustration-freeness on rings]{Undecidability of the existence of a frustration-free spin ring at fixed local dimension}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\subjclass[2020]{81P45, 03D35, 16W50}
\keywords{periodic spin chains, frustration-free Hamiltonians, undecidability, elliptic curves}
\hypersetup{pdftitle={Undecidability of the existence of a frustration-free spin ring at fixed local dimension},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
A rational nearest-neighbour projector may admit a common zero on every open chain and on no ring. We prove that existence on some ring is recursively enumerable complete even at fixed local dimension and rank, with just one forbidden direction varying in a fixed plane. Every recursively enumerable subset of the natural numbers occurs as the parameter set for existence. The periodic zero spaces have rational product bases and the open zero spaces grow at most polynomially. When the local dimension varies, existence on every ring is co-recursively enumerable complete. Consequently the finite cutoff for testing all periodic lengths has no computable upper bound in one dimension. We also obtain an undecidable choice between polynomial and exponential growth for quadratic algebras.
\end{abstract}
\maketitle

\tableofcontents
\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.286\linewidth}YL{.173\linewidth}@{}}
\rowhead
Fixed dimension and rank, one varying direction & Existence on some ring realizes every recursively enumerable set & \link{thm:some}{Thm.}\\
Variable dimension, all open chains frustration-free & Existence on every ring is co-r.e.-complete. No recursive cutoff suffices & \link{thm:all}{Thm.}\\
Four states per site & Open dimension $4N$, periodic dimension zero for $N\ge3$ & \link{lem:curve}{Lemma}\\
One integer polynomial & Periodic dimensions count solutions by their total weight & \link{prop:count}{Prop.}\\
Quadratic algebras over $\Q$ & Polynomial versus exponential growth is undecidable at fixed numbers of generators and relations & \link{cor:growth}{Cor.}\\
\bottomrule
\end{tabularx}}

\section{Two questions about length}\label{sec:two}
Put a copy of $V=\C^d$ at each site and an orthogonal projector $P$ on each ordered pair of successive sites. We assume $P$ has rational entries and nonzero kernel. Write $G_N$ for the common kernel on the open chain, and $K_N$ for the common kernel after adding the bond from $N$ to $1$. The corresponding sum of projectors is frustration-free precisely when the common kernel is nonzero. Rings have $N\ge3$ sites.

Opening a ring preserves every zero state. Closing an open chain imposes just one more local condition. Its consequences depend on the quantifier on $N$.

\begin{theorem}\label{thm:some}
For every recursively enumerable set $S\subseteq\N=\{0,1,\ldots\}$ there are a rational orthogonal projector $P_*$ and independent rational vectors $u,v\in\ker P_*$ on a fixed pair of sites such that
\[
 P(e)=P_*+\frac{(u-ev)(u-ev)^{\mathsf T}}{\|u-ev\|^2},
 \qquad
 e\in S\quad\Longleftrightarrow\quad K_N(P(e))\ne0\text{ for some }N .
\]
Every $G_N$ is nonzero, with dimension bounded by a polynomial in $N$ independent of $e$. Each $K_N$ has an orthogonal basis of rational product tensors. Existence on some ring and existence on arbitrarily large rings are both recursively enumerable complete on a single such family.
\end{theorem}

\begin{theorem}\label{thm:all}
For rational projectors of variable local dimension, deciding $K_N\ne0$ for every $N\ge3$ is co-recursively enumerable complete, even with $G_N\ne0$ for every $N$. There is no computable function of $d$ bounding the first failing ring when one exists.
\end{theorem}

For the last assertion the distinction between existence and computation of a bound matters. At fixed $d$, the simultaneous rank conditions for $K_N\ne0$ are polynomial equations in the entries of $P$. Their ideal is finitely generated, so a finite initial segment suffices. Shiraishi proves this for general graph sequences \cite[Theorems S.3--S.5]{Sh}, and obtains uncomputability using two-dimensional tilings. Theorem~\ref{thm:all} gives uncomputability for cycles alone. In the notation of Theorem~\ref{thm:some}, testing \emph{all} lengths at a fixed $d$ therefore has a finite test even though testing \emph{some} length may encode halting. The energy test here is equality to zero at finite size. The undecidability theorem of Bausch, Cubitt, Lucia and P\'erez-Garc\'ia \cite{BCLP} concerns the spectral gap.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.85cm,y=.78cm,>=Stealth,font=\small]
\draw[rounded corners,fill=ink!3,draw=ink!35] (-.45,-.58) rectangle (7.65,3.26);
\draw[rounded corners,fill=sea!3,draw=sea!40] (7.95,-.58) rectangle (16.05,3.26);
\node[ink] at (3.6,2.83) {\textbf{No marked bond}};
\node[sea] at (12,2.83) {\textbf{One marked bond}};
\foreach \offset in {0,8.4}{
\foreach \i/\lab in {0/{p},1/{p+P},2/{p+2P},3/{p+3P}}{
\node[inner sep=1pt] (x) at (\offset+.52+\i*2.03,1.25) {$\lab$};
\fill[ink] (\offset+.52+\i*2.03,1.70) circle (2.2pt);
}
\foreach \i in {0,1,2}{
\draw[ink,->,thick] (\offset+.62+\i*2.03,1.70)-- ++(1.70,0);}
}
\draw[copper,->,thick] (6.61,1.84) to[out=160,in=20] (.52,1.84);
\draw[sea,->,thick,dashed] (15.01,1.84) to[out=160,in=20] (8.92,1.84);
\node[copper] at (3.6,.57) {$\Gamma_P\quad\text{and}\quad\Gamma_{-3P}$};
\node at (3.6,-.03) {complementary subspaces in $\C^{16}$};
\node[sea] at (12,.57) {restart at $p=O$};
\node at (12,-.03) {one product line on this block};
\end{tikzpicture}
\caption{The fourth bond of a four-site ring. The first three bonds put the two end sites, in closing order, in the span of a translated graph. The closing bond demands a second span. Lemma~\ref{lem:curve} proves their intersection is zero, even for entangled states. A mark replaces the closing condition by a prescribed first site.}\label{fig:closing}
\end{figure}

\section{A rational constraint on four states}\label{sec:curve}
Let $E$ be a smooth elliptic curve with origin $O$ and $P$ a point of infinite order. In this section $P$ denotes the point. Let $\tau$ be translation by $P$, $L=\mathcal O_E(4O)$ and $U=H^0(L)^*$. The embedding sends $p$ to the line of evaluations $v(p)$ in $U$. Define
\[
 X_a=\operatorname{span}\{v(p)\otimes v(p+a):p\in E\}.
\]
Representatives for the evaluation lines can be chosen independently. We use $X_P$ as the allowed pair space.

\begin{lemma}\label{lem:curve}
On any open interval of $N\ge1$ sites the common kernel for $X_P$ is the $4N$-dimensional span of the tensors
\[
 v(p)\otimes v(p+P)\otimes\cdots\otimes v(p+(N-1)P).
\]
Fixing the first site to $v(O)$ leaves just its displayed tensor. On any ring of $N\ge3$ sites the kernel is zero. All these pair constraints can be chosen over $\Q$.
\end{lemma}
\begin{proof}
We recall the multiplication argument for the quadratic presentation of this twisted homogeneous coordinate ring \cite{AV,Pol}. On $E$ two line bundles of degrees at least two and three, respectively, have surjective multiplication on sections. For the first degree two take its base point free pencil and use vanishing of $H^1$ of a positive degree line bundle. Increase that degree one point at a time, using a section of the second factor nonzero at the added point.

Put $L_i=(\tau^i)^*L$. The annihilator of $X_P$ at positions $i,i+1$, starting at zero and identifying sections by pullback, is the kernel of multiplication for $L_i,L_{i+1}$. To see that consecutive kernels generate the kernel of the whole product, let $A$ be the product preceding the last two bundles $B,C$. When $A$ is nonempty, the required assertion after multiplying the earlier factors is surjectivity of
\[
 H^0(A)\otimes H^0(B\otimes M_C)\longrightarrow H^0(AB\otimes M_C),
 \qquad M_C=\ker(H^0(C)\otimes\mathcal O_E\longrightarrow C).
\]
Indeed the two spaces involving $M_C$ are precisely the kernels for $(B,C)$ and $(AB,C)$. Removing two points successively from $C$ filters $M_C$ by line bundles of degrees $-2,-1,-1$. At each removal $C\mapsto C(-p)$ the quotient $M_C/M_{C(-p)}$ is $\mathcal O_E(-p)$ by the evaluation sequences. At degree two the kernel is the inverse pencil. Tensor by $B$ and use the multiplication assertion on each quotient, with $H^1$ vanishing throughout. This proves surjectivity and completes the induction. Dualizing gives the open span, since evaluations span the dual of all sections. Riemann--Roch gives its dimension. Requiring the first factor to be $v(O)$ annihilates products with first section vanishing at $O$. These span the full subspace of sections vanishing at $O$, by the same multiplication argument.

The two end sites in closing order now belong to $X_{-(N-1)P}$, while closure requires $X_P$. Each has dimension eight. A bilinear form annihilating both is a section of $L\boxtimes L$ vanishing on both graphs $\Gamma_a=\{(x,x+a)\}$. The graphs are disjoint. On the curve $(x,b-x)$ their combined intersection divisor consists of the eight points
\[
 2x=b-P\qquad\text{or}\qquad 2x=b+(N-1)P .
\]
The four preimages of $c$ under doubling sum to $2c$ in $E$. Hence the divisor has sum $4b+2(N-2)P$, whereas the restricted line bundle has degree eight and divisor sum $4b$. The two sums differ. A section vanishing on the eight points must vanish on this entire curve. Varying $b$ proves that the bilinear form is zero. Thus the two eight-dimensional spaces are complementary. Contracting the middle sites proves the ring assertion.

Take $E:y^2=x^3-2$ and $P=(3,5)$. The double has $x$-coordinate $129/100$, so the Nagell--Lutz theorem gives infinite order. In the basis $1,x,y,x^2$, the multiplication kernel is rational. It can also be found by spanning pairs of evaluations at consecutive multiples of $P$ until the dimension is eight. Infinitely many distinct points are dense on the curve in the Zariski topology.
\end{proof}

\paragraph{Using a marked bond.}
We take direct sums of site spaces indexed by letters. Forbidden ordered pairs of letters have zero allowed space. For an allowed pair we intersect the specified linear constraints and take the orthogonal projector onto the complement of the resulting total space. Independent tensor factors can be treated separately, since after regrouping factors the joint kernel is the tensor product of their kernels. All subspaces below are rational, so this prescription gives a rational projector by Gaussian elimination.

Include a copy of $U$ at each site. At a marked bond replace $X_P$ by $U\otimes v(O)$. A ring with no mark has zero kernel. With marks, the new factor gives one line per interval and hence a single product line for the entire ring. Labels that change during a computation below preserve the positions of all marks.

\section{Diophantine equations and periodic dimensions}\label{sec:poly}
Let $f(x_0,\ldots,x_s)$ have integer coefficients. Assume $\deg f\ge2$. A lower-degree equation can first be replaced by $f^2+y^2=0$ in one more variable, which is forced to be zero. Use letters $A,D,0,\ldots,s,B$ with adjacent pairs given by concatenations of the blocks
\[
 A\,D\,0^{x_0}1^{x_1}\cdots s^{x_s}\,B,\qquad
 \ell(x)=3+\sum_i x_i .
\]
Only $B A$ is marked. In any ring with a mark the labels parse uniquely. Long constant runs of a single numerical letter give legal open words at every length.

\begin{proposition}\label{prop:count}
For $e\in\N$ a projector of the form in Theorem~\ref{thm:some} has
\[
 \dim K_N=\sum_{\substack{x\in\N^{s+1},\ f(x)=0,\ x_0=e\\\ell(x)\mid N}}\ell(x)
 \qquad(N\ge3).
\]
Its open dimensions are positive and polynomially bounded uniformly in $e$.
\end{proposition}
\begin{proof}
Take the vector $w(x)$ of all monomials through degree $\deg f$, starting with $1$, in a space $W$. Translation by a unit vector in direction $i$ is an invertible rational matrix $T_i$ on these vectors by the binomial theorem. Take $T$ equal to the identity on the other letters.

Place a forward and a backward copy of $W$ at each site. On a bond $a b$ within a block use the two allowed spaces
\[
 (1\otimes T_b)\Sym^2 W,\qquad (T_a\otimes 1)\Sym^2 W .
\]
Fix the forward vector at $A$ and the backward vector at $B$ to $w(0)$ using the boundary bond $B A$. Since
$(w\otimes W)\cap\Sym^2 W=\C(w\otimes w)$ for $w\ne0$, each prepared value forces its successor, including in an entangled tensor. Thus at $B$ the forward value is $w(x)$ and at $A$ the backward value is $w(x)$ for the same block.

On $B A$ require the remaining two registers, in that order, to be in $\Sym^2 W$. Consecutive complete blocks must therefore have identical counts, since the first coordinate is one. On this symmetric space impose the two linear equations
\[
 (f^\flat\otimes\epsilon)z=0,\qquad
 ((\eta-e\epsilon)\otimes\epsilon)z=0 .
\]
Here $f^\flat$ is the coefficient row, and $\epsilon,\eta$ select $1,x_0$. To vary just one forbidden direction we need both auxiliary spaces at the ends of $B A$ to be lines.

Give $A$ and $B$ one-dimensional auxiliary spaces and use $U$ only on $D$ and the numerical letters. Prepare $v(O)$ at $D$ on $A D$, propagate $X_P$ until the next $B$, and leave that interval's last factor free at the bond entering $B$. Every complete block still contributes one elliptic product line. A ring with no $B A$ consists entirely of numerical letters and is still excluded by Lemma~\ref{lem:curve}. Now the only free space on $B A$ before the two tests is one copy of $\Sym^2 W$.

The restrictions of the three rows $f^\flat\otimes\epsilon,\eta\otimes\epsilon,\epsilon\otimes\epsilon$ to $\Sym^2 W$ are independent. Indeed they evaluate on $w(x)^{\otimes 2}$ to $f(x),x_0,1$. In the allowed space after the first test the Riesz vectors for the last two rows are therefore independent and rational. Their linear combination gives $u-ev$. Adding its line projector proves the claimed form.

Each surviving cyclic label word has one rational product line. Different words are orthogonal. The distinguished $A$ occurs once per block, so repeating a block of length $\ell$ gives precisely $\ell$ distinct rotations. This proves the formula.

On an open interval call a block complete if both bounding $B A$ bonds are present. At either such bond a single pinned count already forces the second register to be the same line by symmetry, so even one complete block must pass both tests. All complete blocks have the same counts. There are polynomially many choices of counts, repetition number and the two incomplete end words, since each incomplete word lies in a bounded number of ordered runs. For each word the complete blocks between boundary bonds are pinned. On either incomplete piece, changes of basis by successive products of the $T_i$ reduce each register to adjacent symmetry, giving dimension at most $\binom{N+\dim W-1}{\dim W-1}$ per register. The elliptic factor costs at most $4N$ per piece. This proves the bound, and a constant numerical word has a product realization on every open interval.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:some}]
Apply the Davis--Putnam--Robinson--Matiyasevich theorem \cite{Davis,Mat} to $S$, using $x_0$ for the input. By Proposition~\ref{prop:count}, one witness gives all multiples of its block length. Existence is recursively enumerable by testing successive sizes with rational linear algebra. Choose a recursively enumerable complete $S$.
\end{proof}

\begin{corollary}\label{cor:growth}
For connected quadratic algebras over $\Q$ with fixed numbers of generators and independent relations, it is undecidable whether growth is polynomial or exponential, under the promise of these alternatives. In the exponential case one can arrange that the growth rate is $2^{1/\ell_*}$, where $\ell_*$ is the shortest witness length.
\end{corollary}
\begin{proof}
Give each $D$ a free two-dimensional factor. The rank of the interaction stays independent of $e$, and $B A$ is unchanged. If there is no witness, an open word has at most two incomplete blocks and no fully checked interior block. In particular the number of free factors is bounded. If a witness exists, the complete interior blocks have common length at least $\ell_*$, so the dimension is at most a polynomial times $2^{N/\ell_*}$. Truncate a periodic shortest witness to obtain the matching lower bound up to a constant. Finally, for a pair kernel $X$, the dual of the degree-$N$ part of $T(V^*)/(X^\circ)$ is $G_N$, since the degree-$N$ ideal is the sum of all translates of the annihilator $X^\circ$. The same dimensions hold over $\Q$.
\end{proof}

Piontkovsky \cite[Theorem 11(ii)]{Pion} proved undecidability of equality of the Hilbert radius to certain fixed reciprocals of integers. Here one alternative has radius one and a polynomial bound on every coefficient. The other has radius strictly below one.

\section{All lengths and reversible computation}\label{sec:machine}
We give the local construction in detail. It is important to account for words that start in the middle of a computation. Between two markers the zero space will have dimension at most one.

\begin{lemma}\label{lem:tape}
Given a deterministic machine with a finite number of stacks, initially empty, one can effectively construct nearest-neighbour monomial and difference relations on a marked interval of $m\ge1$ cells. If the machine first halts after $T$ steps, with $T=\infty$ allowed, the interval contributes dimension one for $m<T$ and zero for $m\ge T$.
\end{lemma}
\begin{proof}
A stack instruction reads the control and top symbols, with a blank for an empty stack. It changes the control and pushes one symbol, pops a specified nonblank symbol, or does nothing on each stack. Two stacks suffice for Turing computation by storing the two parts of a tape and keeping the scanned symbol in the control. An extra stack records the instruction at each step, including the old control and read symbols. We describe a reversible simulation with this additional history.

Use a marker $\#$ and require a block between markers to have the form
\[
     L^* H R^* .
\]
Here $L,R$ denote cells to the left and right of a head $H$. The allowed pairs are $\#L,\#H,LL,LH,HR,H\#,RR,R\#$. Every cell carries one symbol of each stack, with the top at the left. The head carries finite control and a finite buffer. A move to the right processes the current cell and changes $H R$ to $L H$. A left move processes the current cell and changes $L H$ to $H R$. A turn processes the end cell using $H\#$ or $\# H$. All rules below are equations of the two words before and after a move. A rejected pair is set to zero. In the quotient a connected component of words contributes one dimension unless it contains a rejected word, when it contributes zero.

\paragraph{Initialization and ready states.}
A checking head starts on the last cell and walks left, requiring every cell it processes to be blank on every track. On the first cell it checks that cell and changes to the initial ready control. A ready head must be on the first cell. In a ready state with blank history top the only backward move is into the checking sweep, requiring the initial control and a blank first cell. A nonblank history top specifies the backward move described below. A halting ready control is rejected.

\paragraph{An instruction.}
On $\# H$ the ready head reads the first cell and becomes a right-moving head holding the instruction. It carries one incoming symbol for each push, including the history record. Sweep to the right, swapping these buffers with their respective cell symbols. The other tracks are untouched. At the last cell perform the same swaps and inspect the displaced symbols. If the displaced history symbol is nonblank, stop in a terminal head state there, retaining the instruction and all displaced symbols. If it is blank, require every other displaced symbol to be blank and turn left, starting the pop buffers with blanks. During the return sweep swap each pop buffer with its track. The return includes the last cell and finishes by processing the first. Require that the displaced tops equal the specified popped symbols. Enter the new ready control, forgetting the instruction. The new history top is its record.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.73cm,>=Stealth,font=\small]
\foreach \y/\t in {3/{ready},2/{outward},1/{return},0/{ready again}}{
 \node[anchor=east,ink] at (2.5,\y){\t};
 \foreach \a in {0,1,2,3}{\draw[ink!60,fill=ink!3] (2.85+1.27*\a,\y-.37) rectangle ++(1.27,.74);}
}
\foreach \j/\a/\b in {0/{a}/{h},1/{b}/{a},2/{\cdot}/{b},3/{\cdot}/{\cdot}}{
\node at (3.485+\j*1.27,3) {$\a$};
\node at (3.485+\j*1.27,0) {$\b$};}
\foreach \j/\a in {0/h,1/a,2/{\cdot},3/{\cdot}}{\node at (3.485+\j*1.27,2) {$\a$};}
\foreach \j/\a in {0/h,1/a,2/b,3/{\cdot}}{\node at (3.485+\j*1.27,1) {$\a$};}
\draw[->,thick,sea] (4.9,2.45)--(6.4,2.45);
\draw[->,thick,copper] (6.4,.55)--(4.9,.55);
\draw[thick,sea] (5.39,1.63) rectangle ++(1.27,.74);
\draw[thick,copper] (4.12,.63) rectangle ++(1.27,.74);
\node[anchor=west] at (8.35,3){history top $a$};
\node[anchor=west,sea] at (8.35,2){buffer holds $b$};
\node[anchor=west,copper] at (8.35,1){pop other tracks};
\node[anchor=west] at (8.35,0){$h$ determines the inverse};
\end{tikzpicture}
\caption{One push onto a four-cell history track. The new record $h$ moves into the first slot. A step that displaces a nonblank history symbol ends at the right marker with that symbol still in the control.}\label{fig:push}
\end{figure}

\paragraph{Local inverse checks.}
For clarity, complete these rules by rejecting every failure of the following inverse tests. In each moving mode away from its entry end the preceding swap is recovered from the head and the cell behind it. At the entry end use the inverse turn or the inverse launch. The launch inverse checks the instruction against the old first cell and the initial push buffers. The turn inverse checks that the pop buffers are initially blank and restores the discarded blank push buffers before undoing the last swaps. A terminal head must be last and invert a turn with nonblank displaced history. At the end of a return keep the instruction until the first cell has been processed. Erase it only if its record is on top of the history stack and its target is the new control. Conversely the ready inverse reads this record, checks the target and restores the prescribed popped symbols before undoing the first-cell swaps. A record inconsistent with the target is rejected. A checking head at the last cell is the only state allowed to have no predecessor. These are tests of the head with one neighbour or a marker. In the one-cell case the successive end operations occur in distinct modes at the same cell. More formally, at each prescribed entrance use the image of the indicated two-letter map as the allowed inverse domain, setting its complement in that mode and position to zero. Interior swap maps are bijective. Failures of forward tests are likewise zero, with the terminal mode the only permitted stop.

It follows that every surviving word can be followed backwards to the blank start. Indeed every unfinished sweep reaches a turn or launch in bounded time. Between successive ready configurations a completed reverse instruction removes one nonblank history symbol, since it undoes a push with blank displacement. A ready configuration with blank history top must pass the entire reverse initialization test. This argument includes tapes with holes or arbitrary buffer contents. The forward and backward maps are partial inverses, so the surviving component, if present, is precisely the initialized path.

Starting blank, the first $m$ instructions fit, since no stack grows by more than one per instruction. A halt up to and including time $m$ rejects the path. Otherwise the next outward sweep displaces a history symbol and terminates successfully, even if another stack is full. This gives the claimed dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Run the construction between every pair of markers, forbidding adjacent markers. Mark each bond entering $\#$ in the elliptic constraint of Section~\ref{sec:curve}. Since only the marker positions matter, the computation commutes with this decomposition into marker patterns. No marker-free ring survives.

One more independent factor ensures that all marker spacings agree. On each interval consisting of a marker and the following $m$ cells run the two symmetric-square registers of Proposition~\ref{prop:count} with $w(j)=(1,j)$, translating once per cell. On the bond into a marker fix its forward register to $w(0)$ and the preceding cell's backward register to $w(1)$, counting that last cell. Within the interval use $T_b$ forward and $T_a$ backward on $a b$, with identity at a marker. Thus the forward value at the last cell and the backward value at the initial marker are both $w(m)$. On each bond entering a marker require symmetry of the other two registers. This enforces equal $m$, with one product line in the auxiliary factor. In each fixed marker pattern the computational factors on the separate intervals are independent, because end moves leave the marker unchanged. Hence
\[
 \boxed{\displaystyle \dim K_N=\sum_{\substack{\ell\mid N,\ \ell\ge2\\\ell-1<T}}\ell .}
\]
There are $\ell$ rotations for spacing $\ell$. All open chains have a zero state, for example a word of left-of-head cells with arbitrary fixed tape, together with open realizations of the auxiliary constraints. For $T=\infty$ every ring survives. For $T<\infty$ every prime $N>T$ with $N\ge3$ fails. This reduces nonhalting to the universal question. Failure is enumerable by finite matrix ranks, proving completeness. A computable bound on the first failure would decide the problem.
\end{proof}

\begin{corollary}\label{cor:ind}
If ZFC is consistent, there is a rational nearest-neighbour interaction on a line whose open chains are all frustration-free and whose periodic chains are all frustration-free, with the latter universal assertion unprovable in ZFC.
\end{corollary}
\begin{proof}
Take a machine searching for a ZFC proof of contradiction. The preceding finite simulation and the existence of arbitrarily large primes are formalizable in ZFC. The universal assertion implies consistency, so the second incompleteness theorem applies.
\end{proof}

\begin{question}
Is there a computable length test for frustration-freeness on \emph{all open chains} when $d$ varies? The construction here leaves every interval of unmarked cells available. Closing the interval is precisely the operation that rules those words out.
\end{question}

\end{document}